\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage{amsmath,amssymb,mathtools}
\usepackage[a4paper,margin=25mm,includeheadfoot]{geometry}
\usepackage{booktabs}
\usepackage[hidelinks]{hyperref}
\hypersetup{linktoc=all,pdfauthor={Skander Jeddi},pdftitle={Arithmetic completion of rank-one pencils}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\F}{\mathbb F}

\newcommand{\T}{^{\mathsf T}}
\newcommand{\bmat}[1]{\begin{bmatrix}#1\end{bmatrix}}
\title[Arithmetic completion of rank-one pencils]{Arithmetic completion of rank-one pencils:\protect\\ coefficient content, weighted valuations, and modular witnesses}
\author{Skander Jeddi}
\date{January 1, 2027}
\begin{document}
\begin{abstract}
We study the arithmetic of independent affine rank-one matrix pencils over the integers. Their minor coefficient ideals coincide with the ideals generated by Boolean evaluations over every commutative ring. Over the integers we give a deterministic polynomial-bit algorithm for the collective coefficient gcd, with genuine original coefficient B\'ezout certificates rather than an enumeration of symbolic minors. A minimum-mean-cycle argument and a large $2$-adic shift give a self-contained integer oracle. At one prescribed valuation, a paired-column representation reduces the binary-weighted optimization to classical valuated matroid intersection and produces an actual Boolean corner. We distinguish collective content from common modular attainment: at one minor order a capped optimum is always attainable without factoring the modulus, whereas a single Boolean common-unit witness is NP-complete under a collective-coprime promise. For simultaneous attainment at all orders we prove deterministic fixed-parameter tractability in generic rank, using two-sided valuation-preserving folded rank condensers and finite-ring representative states; small residue primes can be genuine obstructions. The results are for explicit matrices and independent variables, not unrestricted symbolic rank or the general weighted Edmonds problem.
\end{abstract}
\maketitle
\tableofcontents
\section{Introduction and scope}
Let
\begin{equation}\label{eq:pencil}
 L(x)=D+\sum_{i=1}^{t}x_i u_i v_i\T,\qquad
 D\in\Z^{r\times c},\quad u_i\in\Z^r,\quad v_i\in\Z^c.
\end{equation}
The parameters are independent. We allow zero updates, and work with explicit binary integer inputs. For a positive integer $N$, $\operatorname{bitlength}(N)=\lfloor\log_2N\rfloor+1$; signed integers include a sign bit, and zero has a one-bit magnitude. For an integer matrix $A$, $\Delta_k(A)$ is the nonnegative gcd of its $k$-minors. The same notation over a valuation ring denotes a generator of their ideal, up to a unit. We put $\Delta_0=1$, and use $0$ for an identically zero family or an impossible positive order. Write $g_k$ for the nonnegative gcd of the integer coefficients of all $k$-minor polynomials of $L$, with $g_0=1$. The generic rational rank is $R=\max\{k:g_k>0\}$.

This paper develops the direct scalar rank-one arithmetic behind the independent balanced-pencil programme \cite{structured,ordinary}. Classical rank-one field-rank algorithms \cite{iks,fast} and linear matroid intersection precede our field-rank consequences. Our focus is collective integer content across primes, actual coefficient certificates, and simultaneous capped Smith attainment. The weighted oracle reduction imports classical valuated matroid intersection \cite{murota1,murota2}; it does not purport to improve those algorithms or solve unrestricted weighted Edmonds' problem.

The main arithmetic result (Theorem~\ref{thm:content}) gives a polynomial-bit content algorithm and a polynomial-size certificate consisting of genuine coefficients of original minors. Theorem~\ref{thm:weighted} handles binary weights at one specified discrete valuation. Theorem~\ref{thm:one} constructs an unrestricted modular assignment attaining a prescribed capped order. Theorem~\ref{thm:hard} separates this from the NP-complete Boolean common-unit problem. Theorem~\ref{thm:fpt} decides simultaneous attainment deterministically in $f(R)\operatorname{poly}(\text{input bits})$, without factoring the modulus. No theorem of the predecessor is needed for the rank-one algorithms in this article.

\section{Boolean evaluations and valuation descent}
\begin{lemma}[Boolean coefficient identity]\label{lem:boolean}
For every commutative unital ring, the ideal generated by the coefficients of any fixed minor of \eqref{eq:pencil} equals the ideal generated by its Boolean values. The identity also holds collectively over all minors of a specified order.
\end{lemma}
\begin{proof}
Choosing two columns from the same rank-one update in an alternating determinant gives zero, so every minor is multiaffine. Write it as $f(x)=\sum_{S\subseteq[t]}c_Sx_S$, where $x_S=\prod_{i\in S}x_i$. For the Boolean corner $e_T$ supported on $T$,
\[
 f(e_T)=\sum_{S\subseteq T}c_S,\qquad
 c_S=\sum_{T\subseteq S}(-1)^{|S|-|T|}f(e_T).
\]
Both ideal inclusions follow without division. Taking sums of ideals proves the collective assertion.
\end{proof}
In particular
\begin{equation}\label{eq:gcd}
 g_k=\gcd_{x\in\{0,1\}^t}\Delta_k(L(x)).
\end{equation}
A Boolean rank-one change is an independent size-two permutation contraction: take $A_i=[u_i,0]$, $B_i=[0;v_i\T]$. The identity switch gives zero and the nonidentity switch gives $u_i v_i\T$. The general additive theorem of \cite{structured} therefore gives an alternative content algorithm. We develop an independent, simpler proof for the scalar rank-one specialization.

The factorization in \eqref{eq:pencil} is not a hidden arithmetic restriction. For a nonzero integer rank-one coefficient matrix, take a nonzero column, divide by the gcd of its entries to get a primitive column $u$, and choose an integer row $\beta$ with $\beta u=1$ by extended Euclid. Every column is a rational multiple of $u$ and its multiplier is the integer obtained by applying $\beta$. Thus the remaining factor is integral and found in polynomial bits.

\subsection{The negative-cycle certificate}
Suppose for now that $r=c=d_0$ and the pencil is over a valued field, with value function $\nu$, including $\nu(0)=\infty$. At a Boolean corner $x$ with invertible $M=L(x)$, let $s_i=1-2x_i$, form the matrices $U=[u_i]_i$ and $V\T=[v_i\T]_i$, and put
\[
 X=\operatorname{diag}(s_i)V\T M^{-1}U.
\]
Flipping all variables in $S$ gives by the rectangular Sylvester identity
\begin{equation}\label{eq:flip}
 \frac{\det L(x\text{ flipped on }S)}{\det M}
  =\det(I+X[S,S]).
\end{equation}
In the directed graph on $[t]$, assign weight $w_{ij}=\nu(X_{ij})$ to a nonzero entry and omit zero entries; loops are allowed.

\begin{lemma}[Exact Boolean-cycle criterion]\label{lem:cycle}
The corner attains the collective minimum determinant valuation if and only if there is no strictly negative directed cycle. If a negative cycle exists, flip the vertices of a shortest cycle among minimum-mean-weight cycles. The resulting determinant is nonzero and has strictly smaller valuation.
\end{lemma}
\begin{proof}
With no negative cycle, every monomial of every principal minor is a product along directed cycles and has nonnegative valuation. Expanding $\det(I+X[S,S])$ as a sum of principal minors, including the empty determinant $1$, proves that \eqref{eq:flip} cannot lower valuation.

Otherwise let a shortest minimum-mean cycle have mean $\mu<0$ and length $\ell$. It is simple. On its vertices choose potentials satisfying $h_j-h_i=w_{ij}-\mu$ along the selected successor arcs. This is possible because the total of these differences is zero. Every internal arc $i\to j$ has reduced cost $w_{ij}-\mu+h_i-h_j\ge0$: append the path of the selected cycle from $j$ back to $i$ and use minimality of the cycle mean. Every nonsuccessor internal arc has strictly positive reduced cost, since a zero cost would give a shorter cycle with minimum mean. A diagonal identity term has reduced cost $-\mu>0$. In the expanded determinant $\det(I+X[C,C])$, the potentials cancel along each permutation, and the valuation is $\ell\mu$ plus the sum of reduced costs. The full selected cycle is the unique least-valuation term, so it survives without cancellation, with valuation $\ell\mu<0$. Equation~\eqref{eq:flip} proves the assertion. This argument works in the divisible ordered hull for general value groups; all algorithmic weights below are integers.
\end{proof}
A shortest minimum-mean cycle can be computed without floating point arithmetic: for every starting vertex and length $1,\ldots,t$, use dynamic programming to compute the minimum weight of a closed walk of that length, recording predecessors. Every closed walk decomposes into simple cycles, so the minimum mean found equals the minimum simple-cycle mean. Choosing the shortest walk among minimizers makes it simple; otherwise one of its constituent cycles would be a shorter minimizer. Using one length-$t$ dynamic program per starting vertex takes $O(t^2|E|)$ arithmetic operations, hence $O(t^4)$ for a dense graph, where $E$ denotes its arc set. This directly provides the required shortest minimizer, not just its mean. Comparing the rational means uses polynomial-size integers in the applications below.

\subsection{A purely integer nonzero initializer}
For every Boolean $x$, $\det(L(x)+zI)$ is monic of degree $d_0$. Let $H\ge1$ be an explicit upper bound on the magnitude of the entries of $L(x)$ at every corner, and set
\[
 C_{\max}=d_0!2^{d_0}H^{d_0},\qquad
 a=\operatorname{bitlength}(C_{\max}),\qquad B=2^a.
\]
Every coefficient of the shifted determinant is bounded by $C_{\max}$, by determinant expansion. If $c_h$ is its first nonzero coefficient in increasing degree, then
\[
 \nu_2\det(L(x)+BI)=ah+\nu_2(c_h),\qquad 0\le\nu_2(c_h)<a.
\]
All later terms have strictly greater valuation. In particular every shifted determinant is nonzero and has valuation at most $ad_0$ (if $h=d_0$ its coefficient is $1$). Begin at zero and use Lemma~\ref{lem:cycle} at the prime $2$ on the shifted pencil. After at most $ad_0$ strict decreases the minimum is attained. It is less than $a$ precisely when an unshifted Boolean determinant is nonzero, and in that case the optimized corner is itself such a nonzero corner. Otherwise every unshifted determinant is zero. All bounds and the shifted integer have polynomial bitlength. No symbolic root test, extension field, or search for a suitable prime is needed.

\subsection{Gcd-free aggregation across all primes}
A gcd-free basis of a finite collection of positive integers is a set of pairwise coprime integers greater than one generating each original integer multiplicatively. A simple construction uses only gcd and division \cite{bernstein}: start with the distinct nonunits and replace two distinct entries $a,b$ with nontrivial gcd $q$ by the entries $q,a/q,b/q$, removing units and duplicates. Representability is preserved, and the sum of logarithms of entries strictly decreases by at least $\log2$, so the number of refinements is polynomial in total bitlength. Track exponents through the splitting or recover them by exact division. For nonzero rationals include the absolute numerators and positive denominators and subtract exponent vectors. Zeros are recorded separately.

Retain a list of nonzero corner determinants $f_j$ and let $g$ be their positive gcd. Start from the initializer. For each retained corner form its compression $X$ and a gcd-free basis for $g,|f_j|$ and the nonzero rational entries of $X$. For each basis element $q$ whose exponent in $g$ is positive and equal to the exponent in $|f_j|$, weight the compression arcs by their exponents in $q$. Every prime divisor $p$ of $q$ sees precisely those weights multiplied by the positive constant $\nu_p(q)$. The eligibility test means $\nu_p(f_j)=\nu_p(g)$ for each such prime. If a negative cycle exists, flip the chosen minimum-mean cycle from Lemma~\ref{lem:cycle}. The determinant is nonzero and improves the valuation for every prime dividing $q$, so the new gcd strictly decreases. Append the corner and continue.

If no eligible graph at any retained corner has a negative cycle, the current gcd is exact. For every prime $p\mid g$, some retained corner has valuation $\nu_p(g)$; its eligible basis element containing $p$ certifies global optimality by Lemma~\ref{lem:cycle}. Primes outside $g$ already have collective valuation zero. No prime factor is actually identified.

Every strict decrease at least halves the integer $g$, and the list has polynomial length. Actual corner entries, determinants and cofactor expressions have polynomial bitlength uniformly. Fraction-free elimination, gcd-free refinements, dynamic programming and iterated extended Euclid therefore have polynomial bit complexity. B\'ezout weights for the resulting determinants can be computed by iterated extended Euclid with bounded multipliers: for two $L$-bit nonzero integers choose a B\'ezout pair with magnitudes bounded by the other input magnitude. Each stage adds $O(L)$ bits to the previous multipliers, so a list of $s$ such determinants needs $O(sL)$-bit multipliers.

\subsection{Rectangular selector border}
For $1\le k\le\min(r,c)$, append independent single-entry variables in the border of square size $r+c-k$:
\begin{equation}\label{eq:border}
 \mathcal B(x,Y,Z)=\bmat{L(x)&Y\\Z&0},\qquad
 Y\in\Z[y]^{r\times(r-k)},\quad Z\in\Z[z]^{(c-k)\times c}.
\end{equation}
These are again rank-one variables. Expanding over the last columns and rows, a nonzero monomial in $Y,Z$ identifies a matching of the last $r-k$ columns to top rows and of the last $c-k$ rows to left columns. Its coefficient in the surviving $x$ variables is a signed original $k$-minor polynomial. Every selector pair occurs by matching its complementary rows and columns in increasing order. Distinct matching variables distinguish the matchings, so there is no internal cancellation of this identification. Empty sides are permitted. Thus the content of $\det\mathcal B$ is exactly $g_k$. The square oracle computes it without enumerating selectors or coefficients, since the border adds only $r(r-k)+c(c-k)$ variables. Order zero is immediate and impossible orders or all-zero families have content zero.

For an arbitrary effective field $K$, the same selector border tests existence of a nonzero minor of order $k$ at an actual Boolean corner. In a square border of size $d=r+c-k$, initialize with the formal shift $\eta I_d$ over $K(\eta)$ and use the discrete $\eta$-adic determinant valuation. Every shifted determinant is monic of degree $d$, so all valuations are finite and in $[0,d]$. Lemma~\ref{lem:cycle} needs at most $d$ improving flips to attain the collective minimum; it is zero exactly when the selected unshifted bordered determinant is nonzero. Its original corner then has a nonzero $k$-minor of $L$, by expansion along the selector border. The cofactors have degree at most $d$ in $\eta$ and the compression entries are their linear combinations divided by the common determinant. Their valuations are therefore computable by fraction-free Gaussian elimination (Bareiss) over $K[\eta]$, with pivoting and exact polynomial division, in polynomially many field operations. The degree bounds are determinant bounds and do not require a large field. Testing the finitely many candidate orders and extracting a minor by Gaussian elimination gives the maximum rank and an attaining original Boolean assignment over every field.

\section{Actual coefficient certificates and common subsets}
The determinant values returned by the square oracle need not be individual original minor coefficients. We now recover such coefficients by a different, polynomial-size self-reduction.
\begin{lemma}[Coefficient branch identity]\label{lem:branch}
For a square minor with restricted factors $u_i,v_i$ and a prescribed variable subset $S$, write $M_0(x)$ for the matrix omitting the variables of $S$. Then
\[
 [x_S]\det\left(M_0(x)+\sum_{i\in S}x_i u_i v_i\T\right)
 =(-1)^{|S|}\det\bmat{M_0(x)&U_S\\V_S\T&0}.
\]
The left side extracts the coefficient in the selected variables, leaving the others free.
\end{lemma}
\begin{proof}
With $M_0$ formally invertible, Sylvester's identity gives the coefficient as
\[\det(M_0)\det(V_S\T M_0^{-1}U_S),\]
which equals the stated signed border by the Schur complement. Both sides are integer polynomials in entries, so the identity specializes to every commutative ring without invertibility. The surviving variables are still rank-one by extending their factors by zeros.
\end{proof}
\begin{theorem}[Original coefficient content and certificates]\label{thm:content}
For every explicitly given integer pencil \eqref{eq:pencil}, the coefficient content $g_k$ is computable deterministically in polynomial bit complexity without factoring. If $g_k>0$, one can return polynomially many nonzero genuine coefficients, with original minor row and column selectors, variable supports, and integer B\'ezout weights summing to $g_k$.
\end{theorem}
\begin{proof}
The preceding sections prove the content oracle. Maintain the gcd $h$ of already obtained coefficients, starting with $h=0$. Unless $h=g_k$, some coefficient is not divisible by $h$, where divisibility by zero means being zero. Delete rows one at a time until $k$ remain, testing the content oracle to maintain nondivisibility by $h$; some deletion preserves it because a witnessing minor omits a row. Do the same for columns. This yields a fixed original minor.

Decide each variable by branching on its absence (set it to zero) or occurrence (take its coefficient). The two branches partition the parent coefficient list. Use Lemma~\ref{lem:branch} and the content oracle to retain a branch with a coefficient not divisible by $h$. After all decisions, evaluate the sole coefficient by its bordered determinant, retaining the cumulative sign $(-1)^{|S|}$ from Lemma~\ref{lem:branch}, and replace $h$ by the gcd of $h$ and this signed coefficient. After the first nonzero value, each step strictly decreases $h$ by at least a factor two. Every coefficient has polynomial bitlength by the determinant bound for a border of size at most $k+t$ with original entries. The number of queries, branch dimensions, determinant evaluations and extended gcd operations are polynomial. The stored selectors and supports are actual original choices, and Lemma~\ref{lem:branch} permits checking their integer coefficients directly.
\end{proof}
For two integer matrices $U,V$ with the same $t$ columns, apply the theorem to $U\operatorname{diag}(x)V\T$. Cauchy--Binet gives
\[
 [x_S]\det L(x)_{I,J}=\det U_{I,S}\det V_{J,S}\quad (|S|=k),
\]
and all other coefficients vanish. Hence one obtains
\[
 g_k=\gcd_{|S|=k}\big(\Delta_k(U_{:,S})\Delta_k(V_{:,S})\big)
\]
with genuine common-subset product witnesses. A prime $p$ allows a common independent $k$-set over $\F_p$ iff $p\nmid g_k$. This encodes every exceptional prime in one integer, rather than computing a common basis at each listed prime. The two determinants for a certificate may differ in row selectors. No single common subset is asserted to be good at all primes, and this result is not a general arithmetic-matroid representability theorem.
\section{Binary-weighted rank-one valuations}\label{sec:weighted}
Let $K$ be a field with normalized discrete valuation $\nu:K^\times\twoheadrightarrow\Z$, uniformizer $\pi$ with $\nu(\pi)=1$, and arbitrary binary-encoded signed integer weights $w_i$. Now allow the unweighted $D,u_i,v_i$ in $K$. With $c_S$ a square determinant coefficient, seek the minimum
\[
 \lambda_* = \min_{S:c_S\ne0}\left(\nu(c_S)+\sum_{i\in S}w_i\right),
\]
with $\infty$ when there is no nonzero coefficient. Equivalently this is the Gauss valuation of the determinant of $D+\sum_i x_i\pi^{w_i}u_i v_i\T$. The monomial powers need not be expanded.

\subsection{Paired columns and an actual corner}
For a square $D$ of size $d_0$, the elementary Schur complement gives
\[
 \det\bmat{D&U\operatorname{diag}(x)\\-V\T&I_t}
 =\det(D+U\operatorname{diag}(x)V\T).
\]
The first $d_0$ columns $F_j=(D_{:,j},-(V\T)_{:,j})\T$ are fixed. The remaining column $i$ has the form $q_i+x_ip_i$, with $p_i=(u_i,0)\T$, $q_i=(0,e_i)\T$. Consequently $c_S$ is exactly the determinant with first columns $F_j$ and one column per pair: $p_i$ when $i\in S$, $q_i$ otherwise, in original order. This does not invert $D$.

If the fixed columns are dependent, or the quotient representation by their span has rank less than $t$, all coefficients vanish. Otherwise contract the independent $F_j$ in the linear matroid on the labeled options $p_i,q_i$. Its quotient dimension is $t$. For a $t$-set $A$ of options, define
\[
 v(A)=\nu(\det[F_1,\ldots,F_{d_0},A]),
\]
with value $\infty$ on nonbases and any fixed ordered indexing. This is a minimizing valuated matroid: extend the fixed columns to a basis, so that each determinant is a quotient determinant times a fixed scalar, up to sign. Grassmann--Pl\"ucker exchange writes the product of two quotient determinants as a signed sum of paired exchanged determinants for a fixed element of the first basis outside the second. The nonarchimedean inequality guarantees at least one summand whose valuation is no greater than the original product valuation, i.e. for $e\in A\setminus B$ some $f\in B\setminus A$ satisfies
\[
 v(A)+v(B)\ge v(A-e+f)+v(B+e-f).
\]
The fixed scalar cancels. No quotient coordinates need be computed by the value oracle.

The second matroid is the rank-$t$ partition matroid with one option per pair; its valuation is zero on bases. Assign element cost $w_i$ to $p_i$, zero to $q_i$. Common bases correspond exactly to nonzero coefficients; adding linear costs preserves valuated exchange.

\begin{theorem}[Weighted valuation and original Boolean witness]\label{thm:weighted}
Given explicit unweighted matrices over an effective discretely valued field $K$, with exact field arithmetic, zero testing and valuation access on nonzero field elements, the minimum weighted coefficient valuation is computable by a number of field and oracle operations polynomial in the matrix dimensions and number of variables, independent of the magnitudes of the binary weights and valuations. Equivalently, the combinatorial reduction can use independence and minimum-extension-value oracles for the represented valuated matroid, with basis values computed by the unweighted bordered determinants. A minimizing original coefficient and an actual Boolean corner attaining its valuation are returned. This applies to rectangular minors, at every order.
\end{theorem}
\begin{proof}
We spell out the oracle interface. Independence of a partial set $I$ in the first matroid is tested by the rank of the fixed columns together with $I$, using Gaussian elimination. Ordinary matroid intersection can thus test common-basis feasibility and find a common basis if one exists. If an algorithm uses independent-set valuations, the canonical minimizing extension value
\[
 v^\downarrow(I)=\min\{v(A):A\supseteq I,\ |A|=t\}
\]
is also computable directly in polynomially many exact field and valuation operations. If the forced columns are dependent the value is infinity. Otherwise move $[F,I]$ by an invertible field row operation $E$ to the first coordinate vectors. The finite extension value is the minimum full-row minor valuation of the remaining quotient columns, minus $\nu(\det E)$. On this rectangular matrix choose a nonzero entry of minimum valuation, use it as pivot, and clear its row and column by integral elementary operations (their multipliers are ratios with nonnegative valuation). Iterate on the remaining block; the product of pivots generates the maximal-minor fractional ideal, by invariance under invertible valuation-ring operations and rectangular diagonal form. If rank is deficient the value is infinity. This involves polynomially many pivots and valuations. The partition matroid has extension value zero on independent sets and infinity otherwise.

Use Murota's augmenting algorithm with potentials for valuated independent assignment \cite[Section 3]{murota2}, with the polynomial operation analysis in \cite[Section 7.1]{paesleme}; see also \cite{murota1,murotaindep}. To express intersection as assignment, use two copies of the option ground set, with edges only between corresponding options, the first valuation on one side and the partition valuation on the other. The full matching is exactly a common basis. Negate and scale the minimizing basis valuation for the maximizing convention; the binary linear costs reside on matching edges, not in field entries. The oracles above supply both full-basis and minimum-extension values if needed. No iteration bound depending on the numeric magnitude of the weights is used. In addition to minimum valuation, minimize support cardinality among all minimizers, by minimizing
\[
 (t+1)v(A)+\sum_{p_i\in A}((t+1)w_i+1).
\]
This implements the lexicographic objectives because the first objective is integral and the support cardinality lies between zero and $t$. Scaling and adding element costs preserve valuated exchange. For the minimizing support $S$, the weighted polynomial evaluated at $e_S$ is
\[
 \sum_{T\subseteq S}c_T\pi^{\sum_{i\in T}w_i}.
\]
Each proper subset with nonzero coefficient has strictly larger valuation, since it cannot be better than the optimum and cannot tie by the cardinality choice. Thus the unique least term $T=S$ survives, proving the actual-corner assertion. If no common basis exists, every coefficient and every corner vanishes.

For a rectangular specified order, use the border \eqref{eq:border}, with all selector variables of external weight zero, and apply the square result. Each nonzero bordered coefficient identifies one genuine original minor coefficient and a selector matching; all choices occur. Every nonzero monomial has exactly $r-k+c-k$ selector variables. Minimum total support is consequently minimum original support among the global optima. In the identified original minor, every strict subset of the chosen support is worse by the same argument (use the same matching in the border). The original corner and original selector pair therefore attain the optimum. Order zero has weighted valuation zero at the zero corner, and orders beyond $\min(r,c)$ have value $\infty$.
\end{proof}
This proves the strongly polynomial \emph{oracle reduction}, not a new valuated matroid intersection algorithm. In concrete integer/rational inputs at a specified rational prime $p$, clear denominators and use exact determinant arithmetic and divisibility by powers of $p$; the unweighted bordered entries and their determinants have polynomial bitlength. Binary weights enter only the objective. The rank and extension-value computations may be done by fraction-free elimination: pivot ratios are ratios of subdeterminants of the unweighted input (including forced-column elimination), of polynomial bitlength. Clearing the pivot column by row operations already gives the exact remaining Schur complement, which the subsequent pivot-row column clear leaves unchanged. Potentials and exchange path costs in the augmenting algorithm are formed by additions, subtractions and comparisons of integral oracle values and binary costs in polynomially many operations, so have polynomial bitlength. Thus the reduction gives deterministic polynomial bit complexity in this explicit model.

For dense unweighted rational functions over an effective field $K_0$, the valuation at infinity is minus degree; at a specified monic irreducible $\pi(z)$ use its usual polynomial valuation. Clearing denominators and computing unweighted determinants by polynomial linear algebra costs polynomially many field operations in the explicit degree bounds. Over $\Q$ the coefficient bitlengths are polynomial as well: clear denominators, use fraction-free determinant/cofactor arithmetic with determinant coefficient estimates, and primitive or subresultant polynomial remainder sequences for gcds and reducing rational functions. In particular we do not rely on arbitrary unreduced rational Euclidean remainders. Large binary exponents are represented symbolically in the weights, and the algorithm outputs an objective value and an original support, not a possibly enormous dense determinant. This does not automatically give efficient valuation oracles for sparsely encoded polynomial determinants. Murota's work on mixed polynomial matrices and valuated bimatroids \cite{mixed,bimatroid} provides the classical context; weighted linear matroid intersection is already familiar in the homogeneous case. We do not infer general weighted Edmonds or PIT \cite{hirai}.

A dense $K_0[z]$ version of the unweighted gcd-free content oracle is also valid in polynomial field-operation/degree complexity: replace integer gcd by monic polynomial gcd, log potentials by degrees, and use the minimum-mean criterion at irreducibles. For initialization, the formal perturbation $L+\eta I$ over $K_0(z)(\eta)$ gives valuations between zero and the square dimension at $\eta=0$; all shifted determinants are monic, hence at most that many strict cycle decreases suffice. Exact polynomial arithmetic in the fixed number of variables bounds degrees polynomially. This does not assert a general effective-field coefficient bit bound.

\section{Capped modular completion}
Let $m\ge1$. Since all minor coefficients are divisible by $g_k$, the quantity $\gcd(\Delta_k(L(x)),m)$ is divisible by $\gcd(g_k,m)$ for every integer assignment. We study attainment of this capped bound, rather than a single common exact gcd over all primes.

\begin{theorem}[One-order capped modular completion]\label{thm:one}
For any specified minor order $k$, an assignment $x\in(\Z/m\Z)^t$ satisfying
\[
 \gcd(\Delta_k(L(x)),m)=\gcd(g_k,m)
\]
can be computed deterministically in polynomial bit complexity without factoring $m$.
\end{theorem}
\begin{proof}
The cases $g_k=0$, $m=1$, and $k=0$ are trivial. Otherwise put $g=g_k$ and $m'=m/\gcd(g,m)$. Formally divide all minor polynomials by $g$; this normalized multiaffine family has content one. Our target is normalized specialized content coprime to $m'$. At primes where $\nu_p(g)<\nu_p(m)$ this is precisely the required equality of capped valuations, whereas other primes impose no condition.

Maintain normalized symbolic content coprime to $m'$ after each partial assignment. For the next variable, let $c_0,c_1$ be the normalized contents of the branches at zero and one (compute original contents by Theorem~\ref{thm:content}, then divide by $g$). For every $p\mid m'$, some current normalized coefficient is nonzero modulo $p$; by affine dependence both branches cannot vanish identically, since the first and their difference recover the two coefficient families. Thus $b_j=\gcd(c_j,m')$ satisfy $\gcd(b_0,b_1)=1$. Compute the saturated divisor
\[
 m_0=\gcd(m',b_0^{a}\bmod m'),\qquad a=\operatorname{bitlength}(m').
\]
This contains exactly the full prime powers of $m'$ on primes dividing $b_0$, as $a$ exceeds every prime-power exponent. Compute it by modular powering. By CRT choose the next variable congruent to one modulo $m_0$ and zero modulo $m'/m_0$. At each relevant prime this is a good branch, so the invariant persists.

At the end the normalized value content is coprime to $m'$. All representatives can be taken below $m'$, intermediate matrices have polynomial bitlength, and the oracle and CRT calls number only polynomially many.
\end{proof}
There exists an assignment for which the $k$-minors together generate the unit ideal modulo $m$ if and only if $\gcd(g_k,m)=1$. For rectangular matrices this does not assert that a particular single minor is a unit. The capped target is essential: the integer values of $2+5x$ have gcd one, but none equals $\pm1$.

\begin{corollary}[Finite alphabets]
Suppose $g_k>0$ and every variable has an explicitly listed finite alphabet with distinct residues modulo every prime divisor of $m'=m/\gcd(g_k,m)$, and size greater than the number of such primes. Then there is a capped optimal assignment from these alphabets, constructible without factoring in polynomial time in their explicit size.
\end{corollary}
\begin{proof}
At a current step, for every relevant prime some remaining coefficient (extracting the other variables) is a nonzero affine polynomial in the next variable. At most one value in its alphabet can annihilate the full family modulo that prime. Test candidates by the content oracle and keep one for which all prime constraints hold, which exists by the union bound. The prime count need not be computed; a checkable stronger assumption is alphabet size exceeding $\operatorname{bitlength}(m')$ with all pair differences coprime to $m'$.
\end{proof}
A finite alphabet $a_1,\ldots,a_q$ may itself be realized by a size-$q$ independent permutation contraction with $A=[u,0,\ldots,0]$ and rows of $B$ equal to $a_jv\T$. Failure of the stated alphabet condition is not an impossibility certificate.

\begin{theorem}[Large-prime simultaneous capped attainment]\label{thm:large}
If every prime divisor of $m$ exceeds the generic rank $R$, a single unrestricted assignment attaining all capped order bounds exists and is deterministically computable in polynomial bit complexity without factoring.
\end{theorem}
\begin{proof}
For every positive-content order $k$ preserve the invariant of Theorem~\ref{thm:one} at its modulus $m'_k=m/\gcd(g_k,m)$. Test $R+1$ possible next values $a=0,\ldots,R$. At each prime $p\mid m$, there are at most $R$ relevant orders and each excludes at most one candidate residue, so some candidate is good for all its constraints. For each $a$, by the content oracle compute normalized branch contents $c_{k,a}$ and form $b_a=\prod_{k:g_k>0,\ k\ge1}\gcd(c_{k,a},m'_k)$. Starting with the remaining modulus $m$, successively assign to $a$ all its still unassigned full prime powers supported outside $b_a$: this is the remaining modulus divided by its saturated bad divisor, obtained by modular powering as before. Remove these full powers and proceed through the candidates. Each prime is covered by the existence argument. The factors assigned to different candidates are coprime and multiply to $m$. CRT combines their chosen residues into the next variable while preserving every invariant. This uses $O(tR(R+1))$ oracle calls and polynomial-size integer operations. Zero-content orders hold automatically.
\end{proof}

Small primes can obstruct simultaneous attainment. For instance
\[
 L(x)=\bmat{2x&1-x\\0&2}
\]
has rank-one variable coefficient, $g_1=1,g_2=4$. Modulo $8$, an even $x$ cannot attain the order-two minimum, while an odd $x$ cannot attain the order-one minimum. This does not contradict the one-order theorem.

\section{Deterministic fixed-parameter simultaneous completion}\label{sec:fpt}
For each small prime $p\mid m$ and $a=\nu_p(m)$ define the relevant orders
\[
 K_p=\{k\in\{1,\ldots,R\}:\nu_p(g_k)<a\},
 \qquad D_p=\sum_{k\in K_p}k .
\]
At such an order divide the minor polynomials by $g_k$ and reduce modulo $p$. A residue $\alpha\in\F_p^t$ is good at $k$ iff some normalized minor evaluates nonzero, and then every integer lift of $\alpha$ attains the exact target valuation $\nu_p(g_k)$. Irrelevant orders are automatic.

For context, if a common good residue exists, select one normalized minor from each relevant order nonzero there. Their product is a polynomial of degree at most $D_p$ representing a nonzero function. Reduce it to its unique representative with individual degrees below $p$, using $x_i^p=x_i$. This does not increase total degree. A nonzero monomial has support of size at most $D_p$, so setting all other variables to zero leaves a nonzero restricted representative (distinct monomials cannot merge under zero specialization). A nonzero such polynomial evaluates nonzero at some point by the univariate root bound and induction. Hence if a good residue exists, some is supported on at most $D_p$ coordinates. Moreover a nonzero degree-$D$ reduced polynomial has density at least $p^{-D}$ of nonzero values: induct on the number of variables, conditioning on the nonzero leading coefficient of degree at most $D-b$ in the preceding variables, then apply $1-b/p\ge p^{-b}$ for $0\le b<p$. This supplies an exact finite-support criterion, a deterministic XP search and randomized FPT witness search, but not a deterministic FPT hitting set for arbitrary degree-bounded polynomials. To obtain the stronger deterministic bound, compress the actual rank-bounded matrices and retain linear spans of their reachable states.

\subsection{Two-sided valued rank condensing}
\begin{lemma}[Valuation-preserving folded frames]\label{lem:condenser}
Let $p$ be a specified prime and $1\le R\le\min(r,c)$. There is an explicit family of $q^2$ pairs $P\in\mathcal O^{R\times r}$, $Q\in\mathcal O^{c\times R}$, where $\mathcal O$ is an unramified DVR over $\Z_{(p)}$ with residue field size $q$, such that for every integer matrix $A$ of rational rank at most $R$ some pair preserves every determinantal valuation of $A$ through order $R$. Every pair can only increase the valuations. One may take $q$ polynomial in $p,R,\max(r,c)$.
\end{lemma}
\begin{proof}
Put $n=\max(r,c)$ and take the smallest $q=p^h$ exceeding $\max\{R(r-1),R(c-1),n,1\}$. This is at most $p$ times one plus that bound. Construct $\F_q$ as $\F_p[\theta]/(f)$; monic degree-$h$ irreducibles can be found by enumeration and trial division by monic polynomials of degree at most $h/2$, using only polynomially many operations in $q$. Choose $\gamma\in\F_q^*$ of multiplicative order at least $n$ by checking candidates and their first $n-1$ powers; cyclicity ensures existence. Lift the polynomial $f$ coefficientwise to monic $\widehat f$ and use
\[
 \mathcal O=\Z_{(p)}[\theta]/(\widehat f).
\]
It is a free $\Z_{(p)}$-module with basis $1,\theta,\ldots,\theta^{h-1}$. Elements with nonzero residue are units: their multiplication matrices are invertible over $\Z_{(p)}$. Every other nonzero element can be uniquely written $p^v$ times a unit by extracting the minimum valuation of its basis coordinates. The lifted polynomial is irreducible over $\Q$ by monicity and reduction, so this is a DVR.

For residues $z,w\in\F_q$ use coordinate lifts (also lift $\gamma$) and folded evaluation frames
\[
 P(z)_{ai}=(\widetilde z\widetilde\gamma^a)^i,\quad
 Q(w)_{jb}=(\widetilde w\widetilde\gamma^b)^j,
\]
where $0\le a,b<R$, $0\le i<r$, $0\le j<c$ and the zeroth power is one even at zero. The classical folded rank condenser \cite{forbes,truncation} has the following elementary proof. For a full-column-rank $l\times s$ matrix over $\F_q$ with $s\le R$, regard each column as an independent polynomial of degree $<l$. By an invertible basis change give them distinct leading degrees $d_j$. The determinant of the first $s$ rows of their folded evaluation at $z,\gamma z,\ldots,\gamma^{s-1}z$ has nonzero leading coefficient: the product of their leading coefficients times the Vandermonde in $\gamma^{d_j}$. Its degree is at most $s(l-1)<q$, so some residue $z$ makes it nonzero.

Over $\Z_{(p)}$ take a Smith factorization $A=L D_s H$ of its nonzero diagonal part, with $s\le R$, $L$ consisting of the first $s$ columns of an invertible row matrix, $H$ the first $s$ rows of an invertible column matrix, and $D_s$ the diagonal of powers of $p$. For $s=0$ the assertion holds trivially. Apply folded evaluation independently to $L$ and $H\T$ modulo $p$, giving a pair for which $PL$ and $HQ$ have a unit maximal minor. They admit integral left and right inverses $E,F$ over $\mathcal O$. Therefore
\[
 PAQ=(PL)D_s(HQ),\qquad D_s=E(PAQ)F.
\]
Cauchy--Binet both ways proves equality of all determinantal ideals, with zero minors past the rank; extension to $\mathcal O$ leaves the valuations unchanged. At every other pair, Cauchy--Binet still proves no decrease. This proves the claimed finite family; it may select a different good pair for different $A$.
\end{proof}

\subsection{Finite chain-ring representatives}
\begin{theorem}[Local rank-parameterized attainment]\label{thm:local}
Let $A(x)=D+\sum_i x_i A_i$ be an explicit integer affine matrix family, with independent explicitly listed finite integer alphabets $X_i$. Suppose the rational rank of every allowed evaluation is at most $R$. For a specified prime $p$ and a set $K\subseteq[ R]$, let $v_k\ge0$ be supplied common lower bounds for the valuations of the $k$-th determinantal divisors over all allowed assignments. Write
\[
 D_K=\sum_{k\in K} k,\qquad V=\sum_{k\in K}v_k,\qquad B=V+1 .
\]
Existence of a single allowed assignment attaining every $v_k$ is decidable deterministically, with an actual witness when feasible, in
$f(R,D_K,p)\operatorname{poly}(\text{explicit input bits}, B)$
bit complexity with absolute polynomial exponent. No rank-one condition is needed for this local theorem.
\end{theorem}
\begin{proof}
Empty alphabets are infeasible, and empty $K$ (including $R=0$) requires no test. Otherwise enumerate the $q^2$ pairs from Lemma~\ref{lem:condenser}. At each pair work over the finite chain ring
\[
 S=\mathcal O/(p^B)\simeq(\Z/p^B\Z)[\theta]/(\widehat f).
\]
Compress the pencil to $M(x)=PDQ+\sum_i x_i PA_i Q$ in $S^{R\times R}$. Consider the state of a compressed matrix $M$: the vector of all monomials of degree at most $D_K$ in its $R^2$ entries, including the constant one. Its dimension $H=\binom{R^2+D_K}{D_K}$ depends only on the parameters. Translation by a fixed matrix acts linearly on these states, because each translated monomial expands as a linear combination of monomials of equal or smaller degree over the ring, without division.

At the empty assignment retain its unique state and actual assignment. Inductively retain a set of actual allowed prefix assignments whose states generate the module spanned by \emph{all} attainable prefix states. At each step make candidates by extending every retained prefix by every value in the next alphabet; by linearity these candidates span all new prefix states. Discard a candidate whenever its state is already in the $S$-span of retained candidates; otherwise retain it along with its actual assignment and compressed matrix. The number retained is at most $BH$: each strict submodule enlargement increases cardinality by at least $q$, since the nonzero quotient has a simple quotient of size $q$ over this local chain ring, and $|S^H|=q^{BH}$. This greedy construction preserves the whole module, not merely a rank modulo $p$.

For a fixed compression pair, suppose an assignment achieves every target valuation on the compressed family. At it choose one compressed $k$-minor of valuation $v_k$ for every $k\in K$. Their product has degree $D_K$ in the compressed entries, so its value is an $S$-linear functional of the state vector. At the successful assignment its valuation is $V$, so its image in $S$ is nonzero. If every retained final assignment failed, every such product would have valuation at least $V+1$ there: each order has the supplied lower bound by Cauchy--Binet, and one order must exceed it. Thus the chosen linear functional would vanish on the retained span and therefore every attainable state, a contradiction. At least one retained \emph{actual} assignment succeeds.

Test retained assignments by evaluating compressed minor valuations capped at $B$. Minors of the compressed $R\times R$ matrix can be enumerated as a function of $R$ and evaluated by the division-free Leibniz expansion (or Berkowitz's algorithm), so no division by a zero divisor in $S$ is required. Any compressed success is an original success because compressing cannot lower valuations and the target values are original common lower bounds. Conversely an original success has a preserving pair by Lemma~\ref{lem:condenser}, at which the state search must retain a success. Exhaustion of all pairs thus certifies infeasibility if necessary. Verify any returned original assignment directly.

For the complexity, ring elements have $h$ coordinates modulo $p^B$. Multiply and reduce by $\widehat f$, and invert any unit by lifting its residue inverse $b$ followed by multiplication by $\sum_{j=0}^{B-1}(1-ub)^j$. Valuation is the minimum coordinate valuation capped at $B$. Module membership is elementary elimination over $S$: choose a least-valuation nonzero generator entry, scale by a unit to $p^v$, and clear that coordinate of other generators by division by $p^v$. If the target coordinate is not divisible by $p^v$, reject; otherwise clear it. Drop the pivot and recurse. No hidden generator is lost, because the annihilator of $p^v$ also annihilates the entire pivot vector, all of whose entries are divisible by $p^v$. Hence zero pivot-coordinate combinations are exactly those generated by the remaining cleared generators. If all remaining generators vanish, test the residual target for zero. All computations take polynomial bit complexity in $H,B,h,\log p$ and the number of generators. The $BH$ bound gives at most $BH\sum_i|X_i|$ candidate states per pair; evaluating monomials and recording prefixes uses polynomial-size arithmetic. Constructing the $q^2$ frames and chain ring costs polynomially in $q$, which is polynomial in dimensions times a factor in $p,R$. This proves the stated FPT bound, with polynomial dependence in the \emph{precision itself} $B$ and parameter dependence on $p$, not only on its logarithm.
\end{proof}

\subsection{Global deterministic FPT}
\begin{theorem}[Simultaneous modular Smith attainment]\label{thm:fpt}
For the explicit integer rank-one pencil \eqref{eq:pencil}, there is a deterministic $2^{O(R^2)}\operatorname{poly}(\text{input bits})$ algorithm to decide whether there is an assignment modulo any positive integer $m$ attaining
\[
  \gcd(\Delta_k(L(x)),m)=\gcd(g_k,m)\quad\text{for all }k
\]
simultaneously. It returns an actual unrestricted CRT witness when feasible and never requires a full factorization of $m$.
\end{theorem}
\begin{proof}
Compute every $g_k$ and $R$ by Theorem~\ref{thm:content}. Cases $R=0$, $m=1$ are automatic. Sieve primes up to $R$ and divide off their entire prime powers $p^a$ if present in $m$. This is polynomial in the explicit dimensions and bitlength, no factorization of the residual modulus $m_L$ being necessary. For each removed prime, take the relevant set $K_p$ defined above and use Theorem~\ref{thm:local} with alphabet $\{0,\ldots,p-1\}$ and $v_k=\nu_p(g_k)$. All actual ranks are at most $R$, and these valuations are shared lower bounds. Here $D_p\le R(R+1)/2$, $p\le R$, and $B\le 1+R(a-1)\le1+R\log_2 m$. The monomial dimension $H=\binom{R^2+D_p}{D_p}\le2^{R^2+D_p}=2^{O(R^2)}$. All other factors depending on $R$ (including $R!$ for minor evaluation, the small primes and their field construction) are bounded by $2^{O(R^2)}$, since $q$ is at most $p$ times the polynomial dimension threshold. Thus the global bound is $2^{O(R^2)}\operatorname{poly}(\text{input bits})$, a theoretical FPT guarantee rather than a practical small-rank runtime claim. The normalization observation proves that any good residue can be lifted arbitrarily modulo $p^a$ and that an infeasible local test certifies global impossibility.

Every prime divisor of $m_L$ exceeds $R$, so Theorem~\ref{thm:large} constructs a witness on $m_L$ without factoring. Combine the local residues and large-prime assignment by CRT coordinatewise, preserving the normalized evaluations at the small primes and the capped targets at the others. Verify the capped Smith equalities for the resulting representative vector. This gives the unrestricted witness or exact decision of impossibility.
\end{proof}
This closes the gap between the small-support XP bound and randomized FPT search for this rank-one model. It does not solve unrestricted-rank complexity or general PIT, and it does not assert all instances are feasible. In particular the $2\times2$ example modulo $8$ remains infeasible.
\section{Boolean common-unit hardness}
The preceding modular algorithms deliberately allow arbitrary elements of the residue ring. A quite different problem occurs if the same Boolean corner must serve at every prime.
\begin{theorem}[Boolean common-unit decision]\label{thm:hard}
Given an affine integer linear polynomial $\ell(x)=b+\sum_{i=1}^{t}a_ix_i$ and an odd squarefree modulus $m$ with its prime factorization supplied, deciding whether there exists $x\in\{0,1\}^t$ with $\gcd(\ell(x),m)=1$ is NP-complete, even under the promise $\gcd(b,a_1,\ldots,a_t,m)=1$.
\end{theorem}
\begin{proof}
A proposed Boolean vector can be checked by one evaluation and a gcd. Reduce from 3-SAT, with nonempty clauses. For each clause $j$ choose a distinct prime $p_j>3$ and put $m=\prod_jp_j$. Sieve sufficiently many primes of polynomial size, so the bitlength of $m$ is polynomial. The number of satisfied literal occurrences in clause $j$ is an affine integer function $h_j(x)$ taking values in $\{0,1,2,3\}$ at Boolean corners. Negated occurrences contribute $1-x_i$ and positive occurrences contribute $x_i$. By CRT, choose $b,a_i$ such that $\ell\equiv h_j\pmod{p_j}$ coefficientwise, for every $j$. A Boolean $x$ is simultaneously a unit modulo all $p_j$ precisely when it satisfies every clause. Each individual nonempty clause has a satisfying assignment, so not all coefficients can vanish modulo its prime. This proves the promise and the reduction.
\end{proof}
The same reduction applies to the scalar independent size-two permutation model of Section~2. It also distinguishes collective coprimeness from one common Boolean unit. It says nothing about the difficulty of the unrestricted CRT assignment problem solved above. See also the related matrix completion hardness literature \cite{hardness} and work on simultaneous coprimeness of linear polynomial values \cite{starchak}; the reduction here is included explicitly.

\section{Scope, verification and attribution}
The algorithms preserve the distinctions between local collection, unrestricted common assignments over a specified residue ring, and common Boolean switches. None follows from a universal multiplicative formula for individual Smith forms. The weighted oracle concerns a single prescribed valuation and independent rank-one directions, and its bit-complexity statement requires the effective valuation model specified in Section~\ref{sec:weighted}. The simultaneous algorithm is fixed-parameter tractable in generic rank, not polynomial uniformly in rank. The folded condenser, rank-one field completion and valuated matroid intersection are classical tools and are credited accordingly.

Complementary finite exact controls for the arithmetic, weighted and parameterized algorithms are provided in the accompanying reproducibility archive. They test examples and interfaces, not the general mathematical implications. This manuscript was prepared with AI assistance; it has not received independent human peer review or formal proof verification. No novelty or priority claim is made.

\end{document}